\documentclass[12pt,letterpaper]{article}
\usepackage[margin=1in,top=.98in,bottom=.96in,headheight=27pt,headsep=15pt,footskip=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.93]{helvet}
\usepackage{microtype,graphicx,booktabs,enumitem,xcolor,titlesec,fancyhdr,caption}
\definecolor{ink}{HTML}{143A4C}
\definecolor{wave}{HTML}{066662}
\definecolor{rust}{HTML}{A34128}
\definecolor{dim}{HTML}{4D616B}
\usepackage[colorlinks=true,linkcolor=wave,citecolor=wave,urlcolor=wave,bookmarksnumbered=true]{hyperref}
\setlist{itemsep=2pt,topsep=3pt,leftmargin=2.2em}
\setlist[enumerate]{label=\textup{(\roman*)}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{rust}{\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{5pt}
\newtheoremstyle{tidy}{7pt}{7pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{tidy}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathsf T}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\im}{\operatorname{Im}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\lead}[1]{\par\noindent{\bfseries\color{ink}#1.}\enspace}
\DeclareCaptionLabelSeparator{gap}{.\enspace}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{wave}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{first}{\fancyhf{}\renewcommand{\headrulewidth}{0pt}\fancyfoot[R]{\small\color{dim}\thepage}}
\newcommand{\front}[2]{%
\thispagestyle{first}
\noindent{\sffamily\footnotesize\bfseries\color{wave}LEARNED RESPONSE LABS
\hfill\textcolor{rust}{PROOF CANDIDATE}}\par
\vspace{6pt}\noindent{\color{ink}\fontsize{23.2}{28}\selectfont\bfseries #1\par}
\vspace{3pt}\noindent{\color{ink}\large #2\par}
\vspace{6pt}\noindent{\large Adam Guetz}\hfill{\small\sffamily\color{dim}\today}\par
\vspace{3pt}\noindent{\color{wave}\rule{\linewidth}{.65pt}}\par\vspace{4pt}}

\pdftrailerid{}
\newcommand{\shorttitle}{What does one tree amplitude remember?}
\newcommand{\one}{\mathbf 1}

\newcommand{\bP}{\mathbb P}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\data}[1]{{\small\ttfamily #1}}
\newcommand{\topic}[1]{\par\medskip\noindent{\sffamily\small\bfseries\color{wave}#1}\par\nobreak\smallskip\noindent\ignorespaces}

\hypersetup{pdftitle={What does one tree amplitude remember?},pdfauthor={Adam Guetz},
pdfsubject={Recovering the external configuration from unlabeled poles}}

\newcommand{\bQ}{\mathbb Q}

\newcommand{\Span}{\operatorname{span}}

\newcommand{\secname}[2]{\hyperref[#1]{#2}}

\makeatletter\@addtoreset{equation}{section}\makeatother

\newcommand{\imrow}{\operatorname{row}}

\newcommand{\pic}[3]{\par\medskip\noindent\begin{minipage}{\linewidth}
 \centering\includegraphics[width=\linewidth]{#1.pdf}
 \captionof{figure}{#2}\label{#3}
 \end{minipage}\par\medskip}
\newcommand{\nextpage}{\clearpage}
\newcommand{\fw}{\{i-1,i,i+1,i+2\}}

\begin{document}
\pdfbookmark[1]{What does one tree amplitude remember?}{paper.front}
\front{What does one tree amplitude remember?}{Recovering the external configuration from unlabeled poles}

\noindent
Hold an external configuration fixed and move the point where its
\(m=4\) tree form is measured. Suppose all we keep from each path are
the positions of the poles. Nobody tells us which poles on different
paths come from the same cut. Can we recover the original configuration?

For \(n\ge7\) the answer is yes. In a general graph chart, \(4k\)
rank-one lines through one point determine all \(n\) projective rows
and their cyclic order up to rotation and reversal. Fewer lines through
that point fail even with the complete scalar functions.
The result applies to every strictly positive external frame. Measurements
can be confined to a small open set in the interior.

\pic{ratio}{One match at seven particles. A slope is the negative
reciprocal of a pole location. In each list of fourteen slopes there is
just one ordered triple with the indicated ratio. The proof explains
why certain triples can be matched this way.}{fig:ratio}

\lead{What is visible before the sum}
For \(k\ge2\), half as many lines recover the coordinates entering
the ordinary marked equations, up to their natural changes of basis.
At eight particles and \(k=3\), 199 regular scalar values suffice for
this smaller inverse. A rational example uses only interior points. With joint recovery,
36 general values in a common scale already suffice.

\lead{Where recovery fails}
At \(k=1,n=6\) the poles recover two classes of three labels.
Three different cycles give the same oriented tree on the entire
chart. At one interior point their three quartic disk equations have
pairwise disjoint roots in the same coordinate.

\nextpage
\section{The inverse problem}\label{sec:question}

A tree amplitude in momentum twistors can be represented by a form
on a Grassmannian \cite{AT,ABCCT}. The forward problem starts with a
cyclic list of external rows and produces a rational function in a
chart. Here the chart and some scalar measurements are known. The rows
and all names of cuts have been erased. With one lift column this asks
for the vertices of a polytope from projections that have lost their
labels. Section~\ref{sec:end} compares our path counts with what is
known about that problem.

\topic{Setup}
Let \(k\ge1,\ n\ge k+4\) and let \(Z\) have \(n\) rows in a space \(W\)
of dimension \(k+4\), with all ordered maximal minors positive. A point
of the amplituhedron is a \(k\)-plane represented by \(CZ\), with
\(C\) of full row rank and nonnegative ordered maximal minors. We will
use interior points obtained with all these minors strictly positive.
In the real inverse problem the center lies in this strict image
for every admitted realization.

In a chosen coordinate system write \(Z=(z,\phi)\) with four projected
columns and \(k\) lift columns. A graph chart and its projection are
\[
       Y(X)=\imrow(-X,I_k),\qquad Z\longmapsto z+\phi X,
                   \qquad X\in\C^{k\times4}.
\]
Write \(F_Z(X)\) for the scalar coefficient of the ordinary oriented
tree form in the coordinate volume \(\bigwedge_{j,\alpha}\dd X_{j\alpha}\)
in row order. Thus moving along a line means evaluating this coefficient
there. Pulling back the top form to a line would give zero.

A path through the center has \(X=s u v^\T\), with column vectors
\(u\in\C^k,\ v\in\C^4\). Both directions and the affine coordinate
\(s\) are known. We are given the unordered set of finite poles of the
rational function of \(s\) on each path. Equivalently for our design we
can obtain those sets from finitely many regular values with one arbitrary
nonzero constant multiplier per path.

\begin{theorem}[The external rows]\label{thm:full}
For every such \(Z\) with \(n\ge7\), and also for \(n=6,k=2\), the
\(4k\) coordinate paths in a general chart recover the projective rows
of \(Z\) in chart coordinates, with their cycle up to rotation and
reversal. The center can be chosen in any specified nonempty open part
of the strict image. With fewer than \(4k\) rank-one paths through the
same center, even the complete scalar functions do not suffice in general.
\end{theorem}

The output is in a known coordinate system. The equivalences allowed
are projective row units and the indicated dihedral action. A further
change of the ambient coordinates generally changes the answer.

\nextpage
\subsection*{The smaller inverse}

Split \(z=(\lambda,\mu)\) into two pairs of columns. Write
\([i,j]=\det(\lambda_i,\lambda_j)\) for rows of \(\lambda\).
Define the symmetric cyclic matrix \(Q_\lambda\) by
\begin{equation}\label{eq:stencil}
 (Q_\lambda)_{i,i+1}=\frac{1}{[i,i+1]},\qquad
 (Q_\lambda)_{ii}=\frac{[i+1,i-1]}{[i-1,i][i,i+1]},
\end{equation}
with all remaining entries zero apart from symmetry. Its rows are
relations on three consecutive first spinors. Its kernel is the column
space of \(\lambda\), since two initial values determine a solution
of the recurrence.

The rows of \(J=Q_\lambda(\mu,\phi)\) are the \emph{jump rows}.
For example, interpolate the entries of a column \(f\) as linear
functions of the two first spinors, separately on each successive pair.
The difference of the functions on the two pairs meeting at \(i\)
vanishes at \(\lambda_i\). With the forward difference convention its
value on a row \(x\) is \((Q_\lambda f)_i\det(\lambda_i,x)\).

\begin{theorem}[Two projected columns]\label{thm:jump}
With the hypotheses of Theorem~\ref{thm:full} and \(k\ge2\), the
\(2k\) coordinate lines moving the two columns of \(\mu\) recover
\((J,\lambda)\), up to cyclic rotation, reversal and
\[
                     (J,\lambda)\mapsto(DJ,D^{-1}\lambda G),
\]
where \(D\) is invertible diagonal and \(G\in\mathrm{GL}_2\). Fewer
rank-one lines through the center fail in general, even if they may
move all four projected columns.
\end{theorem}

\pic{paths}{Each colored cell corresponds to one scalar path. At
\(n=8,k=3\) there are 20 poles on each path. The indicated sample
counts use one shared center and 33 further values per path.}{fig:paths}

\noindent
This theorem concerns exactly the projected data in the displayed
gauge. Section~\ref{sec:jump} explains how this determines configurations
of ordinary marked disks. It leaves the physical choice of a complex
transport rule open.

\nextpage
\section{How a pole records an entry}\label{sec:path}

\lead{Input from the forward problem}
A cut \(S\) consists of the endpoints of two disjoint edges of the
cyclic list. Thus \(S=\{i,i+1,j,j+1\}\), with four distinct labels.
Let \(L_S\) be the span of these four external rows. We use the pole
theorem \cite[Corollary~25]{Ordered}. The polar divisors are simple,
of the form \(Y\cap L_S\ne0\), with precisely the following supports.
\[
\begin{array}{ccl}
\toprule
\text{Range}&\text{Number }p&\text{Supports}\\
\midrule
 n\ge k+5& n(n-3)/2&\text{all cuts}\\
 n=k+4& n&\text{four consecutive positions}\\
\bottomrule
\end{array}
\]
This statement is about the full algebraic polar divisor. The related
real boundary description is in \cite[Corollary~8.8]{ELT}. The distinction
matters at \(n=k+4\). The proof below can also be read as an inverse
theorem for a rational top form with the indicated simple poles,
with the scalar ambiguity and sharpness statements using the
ordinary equivariance of the tree.

\begin{lemma}[Slope lists]\label{lem:slope}
For a general chart, the list of negative reciprocal poles on
\(X=s e_j e_\alpha^\T\) is
\[
                \{(T_S)_{\alpha j}: S\text{ polar}\},
                    \qquad T_S=z_S^{-1}\phi_S.
\]
Its entries are nonzero and distinct.
\end{lemma}
\begin{proof}
At a general center each \(z_S\) is invertible. The polar equation
divided by its value at the center is
\begin{equation}\label{eq:polar}
         \det(I_4+T_S X)=0,\qquad
         \det(I_4+s T_S e_j e_\alpha^\T)=1+s(T_S)_{\alpha j}.
\end{equation}
The graph \(\imrow(I_4,T_S)\) is precisely \(L_S\). Distinctness of
the four-spaces follows from independence of every five rows.
General basis choices make each displayed entry and each difference
nonzero. To see this directly, the two blocks of basis changes act
on all \(T_S\) by common invertible left and right factors. Each
nonzero matrix has nonzero prescribed entry generically after these
changes. A zero matrix can be avoided by a general choice of complement.

Finally a general such line misses the intersections of distinct poles
and the zero sets of their residues on the respective divisors. These
are subsets of codimension at least two. At any fixed parameter the
variable chart maps smoothly onto the Grassmannian by the general
linear group action. Varying the parameter costs only one dimension.
Thus no listed pole disappears.
\end{proof}

\nextpage
\subsection*{Working from ordinary interior values}

\begin{proposition}[Interpolation]\label{prop:samples}
On a general coordinate path the reduced numerator has degree
at most \(p-k-4\) and the denominator has degree \(p\).
Thus \(2p-k-4+1\) distinct regular scalar readings suffice on each path.
\end{proposition}
\begin{proof}
The denominator was identified in Lemma~\ref{lem:slope}. To see the
bound at infinity, exchange the projected and lift coordinates defining
the moving entry. The scalar of the top form is regular at the general
point at infinity in this new chart. The Jacobian of the chart change
on the line is \(\pm s^{-(k+4)}\).

Here are details. Permute rows and columns to write the variable
near the line as
\[
             X=\begin{pmatrix}s&r\\ c&M\end{pmatrix}.
\]
The pivot replaces the four blocks by \(1/s,r/s,c/s,M-cr/s\)
up to fixed signs. At \(r=c=M=0\), the first derivative contributes
\(s^{-2}\), the three row entries and \(k-1\) column entries contribute
\(s^{-(k+2)}\), and the remaining derivatives give the identity.
The new scalar has no pole there since a general chart puts this point
away from the finite set of polar divisors. This gives the degree
bound. Cross multiplication now proves uniqueness of interpolation,
since the difference numerator has degree at most \(2p-k-4\).
\end{proof}

\lead{Why this can be a local experiment}
The image of the strictly positive source is open. Indeed one can lift
small changes of a matrix representative \(CZ\) by a right inverse
in the row-vector equation \(cZ=y\), preserving the strict inequalities.
Choose a general center in the prescribed open set and a general basis
there. The algebraic exclusions are proper in the space of charts
for the fixed \(Z\). They cannot exhaust an open set of real charts.
A sufficiently short interval on every one of the finitely many paths
then stays inside the chosen region. Interpolation uses distinct regular
parameters anywhere in these intervals.

If each path uses the same scale, one may share the value at the center.
The two sufficient observation counts in Theorems~\ref{thm:full}
and~\ref{thm:jump} are therefore
\[
                   1+4k(2p-k-4),\qquad 1+2k(2p-k-4).
\]
They count evaluations in this interpolation procedure. The sharp
bounds below concern the number of paths. The distinction is important
since different rational functions on the paths can have related
coefficients.

\nextpage
\section{A change that every measured line can miss}\label{sec:shear}

The two lower bounds come from one symmetry. For a \(4\times k\)
matrix \(B\) replace the external frame by
\[
                        Z_B=(z,\phi+zB).
\]
This is a determinant-one change in the ambient space. It preserves
all ordered maximal minors, and has a particularly simple action on
lines through the chosen center.

\begin{lemma}[Invisible shears]\label{lem:shear}
If \(v^\T B u=0\), the scalar functions of \(Z_B\) and \(Z\) agree on
the whole path \(X=suv^\T\).
\end{lemma}

\begin{proof}
The ambient change acts on the graph chart by
\[
                    X\longmapsto X'=X(I_4+BX)^{-1}.
\]
Indeed \(z+(\phi+zB)X=(z+\phi X')(I_4+BX)\). The differential on
matrix increments \(H\) is
\[
                 H\longmapsto (I_k+XB)^{-1}H(I_4+BX)^{-1}.
\]
The two determinants in this derivative coincide before taking
inverses, by the block determinant identity. Thus the Jacobian is
\(\det(I_4+BX)^{-k-4}\). The ordinary tree transforms by pullback,
since the ambient change carries each tile and its oriented form
to the corresponding tile in the other coordinates. Equivalently this
is the usual graph transition of its top form.

On our path \(XBX=0\) and \(\det(I_4+BX)=1+s v^\T B u=1\).
Hence \(X'=X\) and the Jacobian equals one all along the line.
\end{proof}

Each measured path now imposes one linear condition on \(B\). With
fewer than \(4k\) paths take a nonzero solution, then vary its scalar
multiple. The row set changes. A constant finite set along the variation
would fix every projective row, since a continuous curve in a finite
set is constant. Each fixed row of this unipotent shear kills its
nilpotent part. The rows span the ambient space, ruling this out.

For the jump inverse restrict \(B\) to its last two rows. A nonzero
solution remains with fewer than \(2k\) paths. On
\(J=Q_\lambda(\mu,\phi)\) it adds combinations of the first two columns
to the others. This matrix has rank \(k+2\), since \(Z\) has full rank
and \(\ker Q_\lambda=\im\lambda\). The same argument changes its
projective rows. Both bounds hold for paths chosen successively from
previous readings, by applying the shear to the resulting list.

\nextpage
\section{Which poles belong together?}\label{sec:match}

Suppose \(k\ge2,\ n\ge k+5\). Fix a projected slot \(\alpha\).
The available scalar lists are the \(k\) columns of the following
array with a different unknown permutation in each column:
\[
                        p_S=e_\alpha^\T T_S\in\C^k .
\]
A row corresponds to a polar support. We will identify \(2n\) of
these rows and recover their places in a cycle. No full ordering of
all \(p\) entries on every line will be needed.

\topic{A match one can do by hand}
Take \(k=2,n=7\). At \(x=1,2,4,7,11,12,13\), in that order, let the
projected row be \((1,x,x^2,x^3)\) and the lifts be
\((x^5+x^4,x^5)\). Use the fourth projected slot. The two lists are
\[
\begin{array}{rrrrrrr}
\toprule
147&315&329&407&455&499&579\\
592&678&714&777&873&939&1209\\
\midrule
133&295&308&383&430&473&551\\
563&647&682&743&837&902&1166\\
\bottomrule
\end{array}
\]
For example the top two rows make up the first list. To compute an
entry directly, interpolate the lift as a cubic on four abscissas.
The coefficient of \(x^3\) is the entry by Lemma~\ref{lem:slope}.
For \(x^4\) it is the sum of these abscissas. For \(x^5\) it is
the square of their sum minus the second elementary symmetric
polynomial. The supplied exact check obtains the same lists from
the scalar recursion alone.

The triples in Figure~\ref{fig:ratio} satisfy
\[
                    \frac{329-147}{407-147}
                =   \frac{308-133}{383-133}=\frac7{10}.
\]
They match the supports \(1234,1245,2345\) in that order. One can
check uniqueness for this value of the ratio by trying the two
endpoints in each list. The figure illustrates one successful match.
Our generic theorem will not require a special value of the ratio.

\lead{Interpretation}
The three recovered pairs \((147,133),(329,308),(407,383)\)
are collinear. In fact they come from three four-spaces in one
five-space. What matters is that a general observation can recognize
precisely these coincidences.

\nextpage
\subsection*{A cut by three hyperplanes}

View the four projected columns as linear functionals
\(z_1,\ldots,z_4\) on \(W\). Here subscripts on columns refer to
slots, and a set of labels on a matrix still denotes restriction to
rows. For a fixed \(\alpha\) put
\[
                    K_\alpha=\bigcap_{\beta\ne\alpha}\ker z_\beta.
\]
Each \(L_S\) meets \(K_\alpha\) in a line for general choices. Let \(w_S\)
span it, normalized by \(z_\alpha(w_S)=1\). In the chart the coordinates
of \(w_S\) are exactly \((e_\alpha^\T,p_S)\).

\begin{lemma}[Three four-spaces]\label{lem:triple}
Let \(L_1,L_2,L_3\) be distinct four-spaces in dimension at least
six. Their intersections with a general subspace of codimension
three are collinear projective points if and only if
\(\dim(L_1+L_2+L_3)=5\).
\end{lemma}
\begin{proof}
A general subspace of codimension three cuts a five-space in
dimension two. Conversely suppose the sum has dimension at least six.
Pick one general vector \(w_i\in L_i\) for each \(i\). Modulo any one
of the \(L_i\), the two other vectors have independent images.
Indeed each of the two projected spaces is nonzero and together
they have dimension at least two. So independent representatives
exist, and the three open conditions can be imposed simultaneously.

Now \(D=\Span(w_1,w_2,w_3)\) has dimension three and meets each
\(L_i\) in just the selected line. In \(W/D\) the images of the
\(L_i\) have dimension three. A general subspace of codimension
three in this quotient misses them all away from zero. Its preimage
witnesses the desired independence. The property is open, proving
the converse.
\end{proof}

Because \(Z\) has every \(k+4\) rows independent, any six rows
are independent. The lemma says exactly that three points \(p_S\)
are collinear when the union of their supports has size five.

\lead{No genericity of the rows beyond independence}
The proof varied the three hyperplanes in a chart. It worked for
each fixed arrangement satisfying the stated dimensions. In
particular it applies when the original rows belong to a special
family, such as points on a fixed rational normal curve with all
ordered maximal minors positive.

\nextpage
\subsection*{Recognizing the triples in independently permuted lists}

For each observed list form the ratios
\begin{equation}\label{eq:ratio}
                          \frac{y-x}{z-x}
\end{equation}
on ordered triples of distinct readings. Keep the values shared by
all \(k\) lists in the group associated with the slot \(\alpha\).

\begin{lemma}\label{lem:nolabel}
In a general chart the shared ratios are exactly the ratios of
collinear triples of the \(p_S\). Every such ratio identifies the
ordered triple uniquely in every list.
\end{lemma}
\begin{proof}
Fix the projected columns. The lift columns restrict to coordinates
on the common kernel in \(W\) of the four functionals \(z_\beta\).
On that kernel we can choose them independently subject only to the
open condition of forming a basis. For two different lift
columns, equality of ratios for any two candidate triples is an
algebraic condition. As the columns can be chosen independently
on an open set, this equality can hold generically only if both
ratios are constant in the measuring functional. That means the
differences in numerator and denominator are proportional. This
is precisely collinearity. A collinear triple clearly gives the
same ratio on every list.

To distinguish ordered collinear triples, fix \(K_\alpha\), choose
arbitrary representatives \(u_S\) of the lines, and vary
\(l=z_\alpha\). For three collinear points \(X,Y,Z'\) the ratio
takes the form
\[
                          c\,\frac{l(u_{Z'})}{l(u_Y)},\qquad c\ne0.
\]
Indeed write \(u_Y\) in the basis \(u_X,u_{Z'}\), then divide by
\(l(u_Y)\). Its two nonzero coefficients before division are fixed.
The zero and pole as functions of \(l\) distinguish the ordered
pair \(Z',Y\). The ratio together with these two values in one
separating list determines \(X\), since the ratio differs from one.
Thus distinct ordered collinear triples have distinct ratios
generically. There are only finitely many tests. We can exclude
also accidental repetitions of any such value elsewhere in one list.
\end{proof}

The matched triples now consist of actual \(k\)-vectors given in
a common coordinate system. The matching takes place within a single
projected slot. A second step will identify positions across slots.

\nextpage
\section{Finding the cycle}\label{sec:frame}

Forget order within each recovered triple, and identify repeated
vertices by their now known entries. A five-element set in a cycle
of length \(n\ge7\) induces a union of paths. The numbers of ways
to choose two disjoint edges within it are
\[
\begin{array}{c|ccccc}
\text{path sizes}&5&4+1&3+2&2+2+1&\text{others}\\ \hline
\text{choices}&3&1&2&1&0 .
\end{array}
\]
A choice is determined by its four endpoints. Thus the triples in
Lemma~\ref{lem:nolabel} come precisely from windows of five consecutive
positions. In the window \(12345\) they have the following form.
\pic{windows}{A single window and the resulting pattern at eight
particles. The edges in the right panel record membership in triples.
The geometric points for \(A,B,C\) lie on one line.}{fig:windows}

The supports \(A,C\) consisting of four consecutive positions occur
in two windows each. The remaining support \(B\) occurs only once.
Indeed its one missing middle position separates two pairs, while
the outside gap contains at least two omitted positions. Thus the
vertices in two triples are recognized. Two of them are neighbors
when they occur in a common triple. The result is an \(n\)-cycle
and one additional vertex per edge, giving \(2n\) identified entries
per list.

All these operations use only the lists of a single projected slot.
To reconstruct the four-spaces \(L_S\), we must still decide which
vertex of one cycle corresponds to which vertex of another. A useful
invariant is already present in each cycle separately.

\nextpage
\subsection*{Aligning cycles by directions}

\begin{lemma}[One direction per edge]\label{lem:edge}
Let \(S,T\) be adjacent vertices of the cycle of four consecutive
supports. For each projected slot \(\alpha\), the direction
\[
                       [e_\alpha^\T(T_S-T_T)]\in\bP^{k-1}
\]
is the same. In a general chart it distinguishes this edge from
every other edge of the cycle.
\end{lemma}

\begin{proof}
Write \(K=\ker(z:W\to\C^4)\). The difference of the two normalized
points for a given slot belongs to
\[
                          (L_S+L_T)\cap K .
\]
The sum is the five-space spanned by the corresponding window.
Its intersection with \(K\) is one-dimensional, and the difference
is nonzero by the separation of entries. Its coordinates in \(K\)
are precisely the displayed differences. Two different windows span
different five-spaces since their union contains at least six rows.
Their intersection has dimension at most four. A general \(K\) of
codimension four meets none of these finitely many intersections
away from zero.
\end{proof}

Match the edges by direction. Two adjacent edges meet at just one
vertex, so all vertices match as well. The additional vertex in each
triple follows its edge. In particular, we have \(T_S\) and its graph
\(L_S\) for every four consecutive positions.

\lead{From four-spaces to rows}
Intersect successive four-spaces. Each intersection is the span of
the three common external rows, since the union consists of five
independent rows. Intersect successive three-spaces for the two
common rows, then successive two-spaces for the single common row.
This gives the projective external rows in cyclic order. The choice
of a start and direction is exactly the stated freedom.

\lead{Uniqueness}
A competing positive frame giving the same lists of full length
must realize every required pole with a separate entry. Its consecutive
windows force all the ordered ratio matches above. There are already
exactly \(n\) unordered matches in the data, identifiable without
ambiguity on each list. The same directions therefore match the cycles
for any competitor. This proves the upper bound in
Theorem~\ref{thm:full} for \(k\ge2,\ n\ge k+5\).

\nextpage
\section{What two projected columns determine}\label{sec:jump}

Keep \(\lambda\) fixed and measure only the slots of \(\mu\). Continue
for now with \(k\ge2,\ n\ge k+5\). The preceding construction gives
the two rows of \(T_S\) for each consecutive support and each additional
vertex. Write \(U_S\) for the row plane of the \(2\times(k+2)\)
matrix with those two rows appended to \(I_2\). In the coordinates
\((\mu,\phi)\) it is
\[
                U_S=L_S\cap\ker(\lambda:W\to\C^2).
\]
Equivalently take all relations on the four first-spinor rows in
\(S\) and apply them to the same four rows of \((\mu,\phi)\).

\topic{The row at an intersection}
Index the recovered cycle by \(S_i=\fw\), using indices modulo
\(n\). Write \(U_i=U_{S_i}\) and let \(r_i\) be row \(i\) of the jump
matrix \(J=Q_\lambda(\mu,\phi)\) in Theorem~\ref{thm:jump}. Then
\begin{equation}\label{eq:jumps}
                U_i=\Span(r_i,r_{i+1}),\qquad
                U_{i-1}\cap U_i=\Span(r_i).
\end{equation}
Indeed the two stencil rows are independent by their endpoint
supports. Three successive stencil rows are independent for the same
reason. They are relations supported in a single five-set. On these
relations restriction to \((\mu,\phi)\) is injective, since annihilating
those columns as well as \(\lambda\) gives a relation on five independent
external rows. Thus the independence persists in \(J\).

\topic{The plane at the extra vertex}
Choose arbitrary nonzero representatives \(\widehat r_i=D_i r_i\)
of the recovered lines. The extra vertex between \(U_{i-1},U_i\)
is the plane \(W_i\) on \(\{i-2,i-1,i+1,i+2\}\). It encodes exactly
the row scales needed to reconstruct the first spinors in the same
gauge.

\begin{lemma}\label{lem:extra}
The extra plane satisfies
\[
         W_i=\left\{\sum_{j=i-1}^{i+1}(\lambda_j c)r_j:
                                      c\in\C^2\right\}.
\]
\end{lemma}
\begin{proof}
Form that combination of stencil rows before applying it to
\((\mu,\phi)\). The middle coefficient at position \(i\) is zero by
symmetry and \(Q_\lambda\lambda=0\). The result is supported on the
required four positions. These combinations have dimension two by
independence of three consecutive stencil rows and rank two of the
spinors there. This proves equality after restriction.
\end{proof}

\nextpage
\subsection*{Recovering the first spinors}

Express \(W_i\) in the basis
\((\widehat r_{i-1},\widehat r_i,\widehat r_{i+1})\).
The coefficient plane has one annihilating relation up to scale.
By Lemma~\ref{lem:extra} this is a relation on the corresponding
three rows of \(D^{-1}\lambda\), with \(D=\diag(D_i)\).
Extend it by zeros and take the common kernel of all \(n\) relations.
Each has nonzero end coefficients, since a general choice of first
spinors separates every pair of labels. Two consecutive values
determine all the remaining ones by recurrence. The true columns of
\(D^{-1}\lambda\) lie in the kernel and are independent. Hence it is
precisely their span. This proves Theorem~\ref{thm:jump} in this range.

\topic{An ambiguity the smaller experiment leaves}
Return to the shear of Section~\ref{sec:shear} and take \(B\) with
only its first two rows nonzero. This changes the lift columns by
linear combinations of \(\lambda\). It leaves every jump row unchanged,
and is invisible on all the measured paths in this section. The full
row configuration can vary even when the smaller experiment is repeated
with arbitrarily fine sampling.

\topic{A flag in the space of labels}
Here is the consequence for the unsummed equations. Use the same
letter for a matrix of full column rank and its column space whenever
no confusion can result. Put
\[
             B=Q_\lambda\mu,\qquad V=Q_\lambda\phi,\qquad
             H=\im J,\qquad N=\ker\lambda^\T .
\]
Here \(B\) now denotes the first two columns of \(J\). We know
\[
             B\ \subset\ H\ \subset\ N\ \subset\ \C^n,\qquad
             2,\quad k+2,\quad n-2,\quad n
\]
up to a common diagonal map and a simultaneous relabeling. The
ordered columns \(B,V\) are known in the chosen representatives.
On changing \(\mu\) to \(\mu+\phi R\), with a specified \(k\times2\)
matrix \(R\), they become \(B+VR,V\). This describes a whole family
of targets, including those away from the measured lines. In particular
the inverse still knows where to apply a prescribed change of target.

In these coordinates we can write the equations for individual marked
solutions. This is an algebraic use of the data. Continuing a branch
of those solutions around a loop would be a further operation.

\nextpage
\subsection*{Reading the marked equations}

Let \(d=k+1,\ e=n-k-3\). A marked solution in the ordinary open
set can be recorded as a weighted evaluation plane
\begin{equation}\label{eq:ordinary}
 B\subset M\subset N,\qquad
 M=\im\big[\,w_i(1,x_i,\ldots,x_i^e)\,\big]_{i=1}^n .
\end{equation}
All weights are nonzero and the marks are distinct in \(\bP^1\).
Choose their affine chart to avoid infinity. This is the usual
rational curve description of the four-dimensional scattering equations
\cite{Witten,RSV,CHY}. To relate conventions, write
\(D_i'=\prod_{j\ne i}(x_i-x_j)\). The orthogonal complement of \(M\)
is the degree \(d\) evaluation plane with weights \(1/(w_iD_i')\).
Indeed its columns pair to zero with the displayed ones by Lagrange
interpolation through degree \(n-2=d+e\), and the dimensions add to
\(n\). Thus the two pairs \(B,\lambda\) are evaluations of two pairs
of polynomials of degrees at most \(e,d\) with the indicated weights.

\begin{corollary}\label{cor:marks}
The smaller experiment determines the system \eqref{eq:ordinary}
for every specified \(R\), with \(B\) replaced by \(B+VR\). It also
determines the condition
\begin{equation}\label{eq:contact}
                           \dim(M\cap H)\ge3
\end{equation}
on the individual solutions and the marks of each ordinary solution
up to projectivity and the common dihedral freedom.
\end{corollary}
\begin{proof}
A diagonal change acts on the weights and on all three spaces in
the flag, preserving the inclusions and \eqref{eq:contact}. To see
the marks directly, let \(I\) consist of \(e-1\) positions disjoint
from \(a,b,c,f\). With brackets denoting ordered maximal minors of
\(M\), the Vandermonde formula gives
\[
 \frac{[Iab][Icf]}{[Iac][Ibf]}=
 \frac{(x_b-x_a)(x_f-x_c)}{(x_c-x_a)(x_f-x_b)} .
\]
The weights cancel, as do all factors involving \(I\). These cross
ratios determine the marked line.
\end{proof}

For \(n=8,k=3\) one has \(e=2\). The extra condition is simply
\(M\subset H\). Thus one can test a conic through eight projected
points inside a recovered five-space. No choice of a fourth root
or of its continuation occurs in this test.

\nextpage
\section{When only consecutive supports occur}\label{sec:max}

Now \(n=k+4,\ k\ge2\). Only the \(n\) consecutive four-sets
\(S_i=\fw\) give poles. There are no extra vertices to detect by
the triple rule. We can recognize a neighboring pair by its
intersection instead.

Choose two projected slots and call the other two \(\lambda'\).
Inside the common kernel of the two functionals \(\lambda'\),
of dimension \(k+2=n-2\), the planes \(U_i\) defined as in
\eqref{eq:jumps} are spanned by consecutive jump rows. Every
\(n-2\) of these rows are independent. Indeed the jump matrix has
rank \(n-2\) and left kernel \(\im\lambda'\), in which no nonzero
vector vanishes at two positions for a general choice of \(\lambda'\).
Hence the planes meet in a line precisely for neighbors. This works
also at \(n=6\), where \(n-2=4\).

Use coordinates \((a,b,\phi)\) on this kernel, with \(a,b\) the two
slots being measured. Let \(P_i,Q_i\) be the two row vectors of \(U_i\)
normalized to \((1,0),(0,1)\) in their first two entries. Their entries
on each lift coordinate \(\phi_j\) give two unordered lists. For
each \(j\) form all ratios
\begin{equation}\label{eq:diff}
          \pm\frac{(P_i-P_l)(\phi_j)}{(Q_h-Q_f)(\phi_j)},
              \qquad i\ne l,\ h\ne f ,
\end{equation}
where evaluation means taking the indicated coordinate. This requires
only two unordered pairs of entries, one from each list. Retain the
values up to sign that occur for all \(j\).

\begin{lemma}[Edge signatures]\label{lem:sign}
In a general chart the retained values correspond bijectively to
neighboring pairs \(\{i,l\}=\{h,f\}\). Each value identifies that
one pair in both lists for every \(j\).
\end{lemma}

\begin{proof}
For a neighboring pair let \(r\) span the common line. Using both
bases for it gives
\[
                 a(r)(P_i-P_l)+b(r)(Q_i-Q_l)=0.
\]
This contributes \(-b(r)/a(r)\) up to sign, independently of \(j\).
These signatures are finite, nonzero and distinct up to sign for
general \(a,b\), because the common lines are projectively distinct.

\nextpage
Conversely, the \(k\ge2\) lift coordinates can be chosen independently
subject to basis completion, after fixing \(a,b\). As in
Lemma~\ref{lem:nolabel}, a coincident ratio between two lists must
generically be constant as the lift functional varies. For any
candidate pairing this requires
\[
                        P_i-P_l\ \parallel\ Q_h-Q_f .
\]
Change the basis of \(a,b\) by an arbitrary invertible two-by-two
matrix. Each ordered pair \(P_i,Q_i\) transforms by its inverse.
Thus for a proportionality to survive generically, an arbitrary
combination of \(P_i-P_l,Q_i-Q_l\) must be proportional to an
independent choice of combination of \(P_h-P_f,Q_h-Q_f\). In fact
the two rows of the inverse matrix range over a dense open set
of choices. The two spans must therefore be the same line.

The first span equals
\[
                  (U_i+U_l)\cap\ker a\cap\ker b ,
\]
by the normalization. It has dimension one precisely for neighbors,
and likewise for the second span. Distinct neighbor sums are distinct
three-spaces, by independence of every four jump rows. Their pairwise
intersections have dimension at most two and are avoided away from zero
by a general common kernel of \(a,b\). Thus the two pairs are the
same. All accidental matches with a true signature on an individual
pair of lists can again be excluded by finitely many proper conditions.
\end{proof}

\lead{Finishing both inverses}
In each list the signatures mark the two endpoints of every edge.
Two edges meet when their pairs share an entry. This recovers the
same labeled cycle of supports on all \(2k\) lists and therefore
the planes \(U_i\). Any competitor faces the same constraint. The
two consecutive four-spaces share three rows, so even after the
two imposed linear cuts they meet. Their normalized differences
are nonzero in both slots, forcing a finite nonzero signature.
The unique occurrences in the observed lists force the pairing.

For the smaller inverse take the two measured slots to be \(\mu\).
The intersections give the projective rows of \(J\) and its column
space equals \(N\). The annihilator after the chosen row scalings
gives the first spinors. For full recovery repeat with the other
two slots. By Lemma~\ref{lem:edge} the cycles align by directions,
since even with six positions different five-sets span different
five-spaces. Intersect as before to get the external rows. This
completes Theorem~\ref{thm:jump} and all of Theorem~\ref{thm:full}
with \(k\ge2\).

\nextpage
\section{One lift column}\label{sec:polygon}

For \(k=1\) there is only one list per projected slot. Write
\(t_S=z_S^{-1}\phi_S\in\C^4\). These points have affine polar equations
\[
                            1+X t_S=0 .
\]
We know four independently permuted coordinate lists of the \(t_S\)'s.
To recover their entries we use coplanar quadruples. First we need
two facts about this configuration for every fixed strictly positive
\(Z\).

\begin{lemma}[The dual configuration]\label{lem:dual}
For \(n\ge6\) no three polar points are collinear. Every polar point
belongs to a coplanar four.
\end{lemma}

\begin{proof}
Consider the positive cone on the external rows in real dimension
five. It is pointed. For instance a functional vanishing on the
first four and positive on the rest is nonnegative there, so any
nonnegative relation would have to be supported on the first four
independent rows. All rows generate extreme rays, as also follows
from the facet description below.

A hyperplane on four positions supports this cone precisely when
the signs on all omitted rows agree. The signs alternate on passing
each of the four chosen positions, by positivity of the ordered
five-minors. Equivalently the chosen positions occur in even runs
in the cyclic order, hence form two disjoint edges. These are all
the facets since any four rows are independent and no five lie
in a hyperplane. Each facet is simplicial and every row belongs
to one.

Normalize the inward normals at a strict interior vector \(Y_0\).
In coordinates where \(Y_0=(0,0,0,0,1)\), the normals are
\((-t_S,1)\). Each is an extreme point of this affine slice of the
dual cone. Indeed a convex decomposition would require all its
summands to vanish on the same four independent rows. Three collinear
points would put one between two others. This argument also excludes
projective collinearity in any other chart.

Finally a fixed edge belongs to \(n-3\) supports as a whole edge
and to one more via the two neighboring edges. Their normals
vanish on both rows of the edge. Thus \(n-2\ge4\) polar points
lie in a projective plane. Every support contains such an edge.
\end{proof}

The proof allows special coplanar quadruples beyond these mandatory
ones. We will have no need to exclude them.

\nextpage
\subsection*{A determinant on three lists}

Select an ordered tuple of four distinct entries from each of three
lists. Put the three tuples next to a column of ones and test the
resulting four-by-four determinant for zero.

\begin{lemma}[Three projections]\label{lem:tuples}
For a general choice of center and chart this test passes exactly
on three projections of the same ordered coplanar quadruple.
\end{lemma}

\begin{proof}
First fix a center so all polar points are finite. For each ordered
tuple of underlying points, vary the direction of projection. Its
four readings modulo constants fill a subspace of
\(\C^4/\Span(\one)\) of dimension equal to the affine dimension of
the tuple. By Lemma~\ref{lem:dual} this dimension is two or three.

A determinant vanishes identically in the three directions exactly
when the three subspaces are the same plane. Indeed if one is full,
pick independent vectors in the other two, then complete them. If
two planes differ, choose a vector in one outside the other, then
an independent vector in the third space. The plane avoided still
has a vector outside the span of those chosen. Independent directions
can be required throughout, being an open condition.

Equality of the three planes means equality of the affine dependence
of the ordered tuples up to scalar. We show that varying the center
distinguishes any two different ordered coplanar tuples. Fix homogeneous
representatives \(u_i,v_i\) of the respective polar points,
\(i=1,\ldots,4\), with relation coefficients \(c_i,d_i\), all
nonzero. Normalizing at a center \(l\) changes the first coefficients
to \(c_i u_i(l)\), and similarly for the second tuple. Proportionality
for all \(l\) would give
\[
             c_i d_j u_i(l)v_j(l)=c_j d_i u_j(l)v_i(l)
                             \quad(i\ne j).
\]
Since \(u_i,u_j\) are distinct linear factors, unique factorization
forces \([u_i]=[v_i]\) for every \(i\). There are only finitely many
tuples, giving the result for a general chart.
\end{proof}

Run the test on lists \(1,2,3\) and on lists \(1,2,4\). Every point
occurs. Each projection separates points, so the first entry identifies
the matches across both runs. Even a competing arrangement must
supply a true coplanar tuple through each point, hence must use
these matches. This recovers all four coordinates.

\nextpage
\subsection*{Returning from facets to vertices}

For the real experiment at an interior center all orientations needed
to undo polarity are already known. Evaluate every homogeneous polar
normal as \(+1\) at the center. Intersect the half-spaces
\[
                        (-t_S,1)\cdot y\ \ge\ 0 .
\]
By the facet description in Lemma~\ref{lem:dual}, the resulting cone
has precisely the external rows as its extreme rays. Thus the projective
rows are known. To work in an affine space one may intersect with
the hyperplane where the sum of the normalized normals is one.
Their sum is strictly positive away from zero on the cone, since the
cone is pointed. Vanishing of a normal on a row now gives us the
supports themselves.

\pic{exception}{Join two recovered rows when they occur together
at least four times at six positions, or at least five times at
seven. At six, pairs at distance three (in red) pass the same test
as neighbors. At seven, precisely the cycle survives.}{fig:exception}

A neighboring pair occurs \(n-2\) times. A nonneighboring pair
occurs at most four times, since there are only two choices of an
incident edge at each position. Hence for \(n\ge7\) joining pairs
with count at least five recovers the cycle, completing
Theorem~\ref{thm:full} for one lift column.

At six positions the nine facets are precisely the complements of
an odd and an even label. A pair in one class occurs three times,
a pair in different classes four times. Thus incidence gives the
complete bipartite graph on two triples. The six alternating cycles
up to rotation and reversal can be written by fixing the three odd
positions and permuting the even labels. We next ask whether regular
values of the full scalar can separate those cycles.

\nextpage
\section{What the six-point scalar forgets}\label{sec:six}

\begin{proposition}\label{prop:six}
At \(n=6,k=1\), all six alternating cycles have the same tree
coefficient up to sign on the entire chart. Three give either sign.
Three preserve the original strict positivity with the given row
representatives and give the same oriented coefficient.
\end{proposition}
\begin{proof}
Write \(z'=z+\phi X\). On five ordered positions \(I\) use the
simplex coefficient
\[
                 [I]=\frac{\det(\phi,z')_I^4}
                    {\prod_{i\in I}\det z'_{I\setminus i}},
\]
where deletion preserves the order. The formula follows, for instance,
from the logarithmic volume in simplex coordinates. It is alternating
since an adjacent transposition changes three denominator signs.
The six-point coefficient is the sum of the three \([\widehat j]\)
omitting an even position \(j\). Indeed coning from the first row
over the facets missing it gives these three simplices. This is
also the corresponding tree recursion \cite{ABCCT}.

Permuting the even positions permutes the three summands. Deletion
from the permutation has sign equal to the full permutation sign,
since the two omitted indices have the same parity. The same applies
to all six ordered maximal minors, including deletion of an odd row.

For clarity, odd and even omissions give equal sums. Take a basis
\(c,d\) for the left kernel of \(z'\) and let
\(\Delta_{ij}=c_i d_j-d_i c_j\). By complementary minors
\[
       \det z'_{\widehat{i,j}}
            =K(-1)^{i+j}\sgn(j-i)\Delta_{ij}
\]
for one nonzero \(K\). The product over \(i\ne j\) of the signs
is \((-1)^{j+1}\). Cofactor expansion in \(\phi\) gives the numerator
as \(K^4(d_j c^\T\phi-c_j d^\T\phi)^4\). Therefore the alternating
sum reduces, up to a common factor and with \(x_j=c_j/d_j\), to
\[
                 \sum_{j=1}^6
           \frac{(c^\T\phi-x_j d^\T\phi)^4}{\prod_{i\ne j}(x_j-x_i)}
                     =0
\]
by Lagrange interpolation. This calculation on a dense open gives
a rational identity. Rotations and reversal preserve the coefficient
since every induced five-cycle or five-entry reversal is even.
\end{proof}

\nextpage
\subsection*{The ambiguity changes the disks}

The tree is invariant under nonzero row rescalings. Thus the sign
distinction in Proposition~\ref{prop:six} persists with absolute
calibration even for projective data. Here is an example in which
the three choices giving the same sign have completely disjoint
sets of ordinary solutions in a common coordinate.

Use a frame \(Z_0\) and target \(Y_0\) in affine coordinates
\[
 Z_0=(\one,U,V,L,R)=
 \begin{pmatrix}
 1&2&0&2&0\\1&1&1&-1&1\\1&-1&1&-1&-1\\
 1&-2&0&2&0\\1&-1&-1&-1&1\\1&1&-1&-1&-1
 \end{pmatrix},\qquad
 Y_0=(1,u,v,\nu,r).
\]
All increasing five-minors equal \(48\). Choose the target and an
auxiliary projection parameter by
\[
             (u,v,\nu,r,h)=(1/13,2/17,1/19,1/23,1/3).
\]
Center the chart with
\[
 \lambda_i=(U_i-hR_i-u+hr,V_i-v),\quad
 \mu_i=(L_i-\nu,R_i-r),\qquad \phi_i=1.
\]
Define
\[
 w=2\one+uU+3vV+\nu L+3rR,\qquad
 c_i(x)=w_i+(-1)^{i-1}x.
\]
Then \(Z_0^\T c(x)=12Y_0^\T\). All \(w_i>0\), so the target is
strict. These identities persist under the even-position permutations.
After undoing each permutation the same \(c(x)\) is used in the
original label space. The parameter \(x\) is a common affine coordinate
on \(\bP(\ker z^\T)\), since \(w\) and the alternating vector give
two independent elements of this two-dimensional kernel.

\lead{Where the order reappears}
Here \(d=e=2\). The plane \(M^\perp\) must contain \(\lambda\)
and be orthogonal to \(B=Q_\lambda\mu\). A third column \(g\)
modulo \(\im\lambda\) therefore corresponds under \(Q_\lambda\)
to a nonzero vector in \(\ker z^\T\), up to scale. Indeed
\(Q_\lambda\) maps the quotient isomorphically onto
\(\ker\lambda^\T\), and symmetry converts \(B^\T g=0\) to the
remaining two equations. To find \(g\) for the vector \(12c(x)\),
one has to use the cyclic order.

\nextpage
\subsection*{Four roots per order}

Take \(g_i=\sum_{j<i}12[\lambda_j,\lambda_i]c_j(x)\), where the
bracket here is the two-by-two determinant. The interpolation formula
after \eqref{eq:stencil} gives \(Q_\lambda g=12c(x)\). Indeed
crossing row \(i\) adds the linear function
\(12c_i(x)\det(\lambda_i,\cdot)\), and the total change is zero
by \(\lambda^\T c(x)=0\).

The rows \((a_i,b_i,g_i)=(\lambda_i,g_i)\) must lie on a conic,
so take
\begin{equation}\label{eq:quartic}
              f(x)=\det\big[ a_i^2,\ a_i b_i,\ b_i^2,\
                                 a_i g_i,\ b_i g_i,\ g_i^2 \big]_{i=1}^6 .
\end{equation}
The column degrees bound the degree by four. In this example each
of the six polynomials has degree four and is squarefree. Every
three-row minor of \((\lambda,g)\) is coprime to \(f\). Thus at each
root no three points are collinear, the conic is smooth, and the
plane is a weighted quadratic evaluation plane. Its orthogonal
complement is another one by the calculation of Section~\ref{sec:jump}.
There is no root at infinity. This identifies all four solutions of
\eqref{eq:ordinary} per order.

\pic{different}{One root interval for each of the three positively
oriented choices. The bounds in millionths follow by substitution
at the two endpoints. Pairwise coprimality checks the other roots
too.}{fig:different}

The six monic quartics are pairwise coprime over \(\bQ\), as checked
by \data{six.py}. Nonvanishing of their discriminants and resultants
also gives generic separation. The hypothesis of hidden order matters.
For instance, requiring all ordered three-minors of
\((\one,U-hR,V)\) to be positive selects just the original cycle among
the six representatives above. This extra planar information is
absent from the scalar experiment.

\nextpage
\section{One simplex and the role of scale}\label{sec:simplex}

For \(n=5,k=1\) the five polar points are affinely independent.
Write \(t_i\) for the polar column omitting row \(i\), and \(T\)
for the matrix of rows \((1,t_i^\T)\). The simplex formula gives
\begin{equation}\label{eq:simplex}
                    F_Z(X)=\frac{\det T}{\prod_i(1+X t_i)} .
\end{equation}
Indeed multiplying \((\phi,z)\) by the columns \((1,-t_i)^\T\),
with \(t_i\) viewed as the lower block, gives a diagonal matrix
with entries \((-1)^{i+1}\det(\phi,z)/\det z_{\widehat i}\).
Taking determinants gives the numerator, and each deleted determinant
changes by its displayed linear factor. Conversely any affinely
independent five points give such a simplex by duality.

\begin{proposition}\label{prop:simplex}
For general data with scale erased, four independent lines give
\((5!)^3\) possible unordered simplices, and five general lines suffice.
With absolute calibration four general lines suffice. Both numbers
are sharp for recovery of the unordered projective rows.
\end{proposition}
\begin{proof}
Use the four directions as coordinates. Keep the first list in a
fixed order and permute the other three independently. Every assembly
is generically affinely independent, and each gives its own unordered
set. The corresponding dual basis can always be signed to give
a positive realization with the center in the interior, ordering
the basis with positive determinant. A fifth general direction
separates finitely many distinct sets, since it separates their
finite union of distinct points. Dependent directions leave a shear
as in Section~\ref{sec:shear}.

With absolute calibration the value at the origin gives \(\det T\)
in the original coordinates. After accounting for the known basis
change, compare determinants of the possible assemblies up to sign.
As polynomials in the list entries these determinants can agree up
to sign only for identical row matches. Indeed each monomial chooses
entries in four different rows. For any two columns an entry pair
fails to occur together precisely when assigned to the same row.
This recovers all matches. The excluded polynomial equalities are
proper for a fixed simplex in a general chart as well, since a
basis change carries any simplex to any other.
\end{proof}

A simplex has twelve cycles up to rotation and reversal. The scalar
retains only the parity of its order if calibrated, leaving six
cycles, since the dihedral group on five positions consists of even
permutations. Erasing scale leaves all twelve.

\nextpage
\section{Two experiments with interior values}\label{sec:examples}

In this section all measurements are regular. We use a fixed chart
throughout each experiment and take a separate list of values on each
path. The examples follow the explicit interpolation and matching
procedure. We give smaller generic counts in Section~\ref{sec:short}.

\topic{Eight particles and three lift columns}
Number the rows \(i=0,\ldots,7\). Take
\[
 Z_{ij}=i^j\quad(0\le j\le6),\qquad H_{ji}=(1+i(i+3))^j\quad(0\le j\le2),
\]
where zeroth powers are one. Use the first seven rows \(Z_7\) and set
\[
 T=\begin{pmatrix}
 3&10&-2&0&-4&7&4\\
 11&1&-6&0&-12&-5&-7\\
 11&-6&-11&8&-8&-5&7\\
 4&5&12&8&12&-12&11
 \end{pmatrix},\quad
 D=(T Z_7^{-1},0),\qquad c=\frac{32}{4590729}.
\]
In the experiment the unknown configuration is
\[
               Z'=Z S^{-1},\qquad S=\begin{pmatrix} cT\\ HZ\end{pmatrix}.
\]
The determinant of \(S\) is positive. On any coordinate path
the matrix \(H_X=H-cXD\) satisfies
\(H_X Z'=(-X,I_3)\). All maximal minors of \(H_X\) at \(s=33\)
are at least half their values at zero. There are \(12\binom83=672\)
comparisons. Since changing one row makes the minors affine, all
twelve segments stay strictly inside.

Read the scalar at \(s=0,\ldots,33\) on each path. Each denominator
has twenty roots and the numerator has degree at most thirteen.
The checker uses the first two slots as \(\mu\), a swap of column
pairs. From the six corresponding lists it obtains the jump rows,
then the extra planes and the common kernel for the first spinors.
All twelve lists together recover the eight actual projective rows
of \(Z'\). Both comparisons include the recovery of order up to the
dihedral action.

The experiment uses \(1+6\cdot33=199\) values for the smaller
inverse and \(1+12\cdot33=397\) for full recovery. The program
\data{exact.py} performs all these operations over \(\bQ\), including
the comparison of the reciprocal row scalings for the jump rows and
the first spinors.

\nextpage
\subsection*{Seven particles and one lift column}

Here is a design where one can certify every tuple test without
searching through all possible triples of ordered quadruples.
Use \(i=-3,\ldots,3\), put \(w=(6,1,1,4,5,8,5)\), \(m=\sum w_i\),
and take
\[
       \phi_i=1,\qquad z_{ij}=m i^j-\sum_l w_l l^j,\quad 1\le j\le4 .
\]
The five-minors are positive by Vandermonde, and \(w/m\) represents
the center. Among the fourteen polar points there are no collinear
triples and exactly 42 coplanar quadruples. The \(42\cdot24=1008\)
ordered dependences are projectively distinct. The last coordinates
of the fourteen points are distinct as well. These finite tests are
in \data{construction.py}.

Clear denominators by a common factor and let \(H\) be the maximum
absolute entry of the resulting integer vectors. Set
\[
    b=1+192H^3,\qquad
    v(q)=\frac{(1,q,q^2,q^3)}{1000(b^{16}+1)^3},\qquad
    q\in\{b,b^4,b^{16},b^{16}+1\}.
\]
For the first three directions the determinant of
Lemma~\ref{lem:tuples}, after suppressing scales, is an integer
polynomial evaluated at \(b\). Its exponents \(i+4j+16l\),
\(0\le i,j,l\le3\), are distinct and each coefficient is a
determinant bounded by \(24H^3\). Vanishing forces each coefficient
to vanish by successive reduction modulo \(b\). Replacing the
third direction by the fourth makes an invertible triangular binomial
change to its coordinate columns. Their entries are bounded by \(6H\),
so the same argument applies. Thus in both runs a zero is a
polynomial identity in independent directions.

The large integer also makes sorting sufficient in this particular
case. Differences of the last integer coordinates have magnitude
at least one, while \(2H(1+q+q^2)<q^3\). Hence the four lists have
the same sorted order. The reader in \data{seven.py} inverts the
direction matrix and recovers the cycle from the planes with five
points, whose annihilators are the external edges for this example.
There are \(1+4\cdot23=93\) distinct settings. To check positivity
at time 23, add \((-23v(q),0)\) times the inverse of the first five
external rows to the first five weights of \(w/m\). All seven remain
positive, hence so do the weights on the entire segment. The large
separation constant makes this an exact arithmetic design.

\nextpage
\section{Fewer values by fitting the paths together}\label{sec:short}

For the eight-particle problem there is a much shorter experiment
if one can solve simultaneous algebraic equations. The following
counts are generic and concern data on one fixed configuration per
experiment. The configuration and the sampling parameters are jointly
general. Here we use a single scalar calibration on all paths.

\begin{theorem}\label{thm:small}
At \(n=8,k=3\), six general nonzero settings on each of the six
paths of Theorem~\ref{thm:jump} suffice for that inverse. With
absolute scalar calibration, four general nonzero settings on each
of the twelve paths of Theorem~\ref{thm:full} and one further general
setting on any one of them suffice for the full inverse. Thus the
two counts are \(36\) and \(49\). They require no reading at the
center.
\end{theorem}

\topic{The dimension of the observations}
Regard the complete path functions as a point of an algebraic
family, represented by their numerator and denominator coefficients
with denominator constant one. This uses the rational dependence
of the tree on the data, for example by the tree recursion. Work
over \(\C\) on the general open of the experiment. Let \(r\) be
the dimension of the image. For the twelve paths \(r=48\). Indeed
eight projective rows in dimension seven have \(8\cdot6=48\)
parameters, and the full inverse is finite. Row scalings have no
effect on the tree, first by positive reparametrization of the source,
then by rationality.

For the six paths we have \(r\le35\), even with a free common
multiplier. To see this, write \(z=(\lambda,\mu)\). The changes
\[
       \lambda\mapsto\lambda G,\qquad
       (\mu,\phi)\mapsto(\mu,\phi)+\lambda L,\qquad
       G\in\mathrm{GL}_2,\quad L\in\C^{2\times5}
\]
change all six functions by at most one common factor. Indeed they
preserve the measured graph points under the ambient coordinate
change. The diagonal blocks of its derivative on the graph
coordinates give a constant determinant there, since only the
first two projected coordinates enter the shear into the lift.
Equivalently, a change of basis in \(\lambda\) multiplies the
coefficient by \((\det G)^{-3}\), and the two additive changes
have determinant one on the chart along these paths. The orbit
has dimension \(4+10=14\). An ambient projectivity fixing these
eight general rows is the identity, and the block on the last five
coordinates is fixed. Thus \(r\le48-14+1=35\).

The same dimension bound allows competitors whose reduced degrees
drop. Indeed the product of all normalized polar factors clears the
poles without reducing the fractions. Every cut bracket at a strict
center is nonzero by Cauchy--Binet. Its nonzero summands have
one sign since the four positions form two adjacent pairs. Here the
eight rows form a projective frame, so changing them amounts to
changing coordinates and row units. The cleared coefficients are
regular near any such center by taking finitely many derivatives
of the fixed tree in the new coordinates. Passing to reduced functions on
any such stratum can only lower the dimension.

\nextpage
\subsection*{Counting the agreements of a competitor}

Write \(d_0=6\) or \(12\) for the number of paths. For a subset \(A\)
of \(a>0\) paths let \(r(A)\) be the dimension of the projection
of the complete family to those paths. Its differential rank at
a general point equals \(r(A)\) in characteristic zero. All paths
share one nonconstant reading, their value at zero. For six paths
one can simply vary the common multiplier. For twelve, rescaling
the lift columns changes this reading by the corresponding volume
factor. Hence
\begin{equation}\label{eq:rank}
                     r(A)\ \ge\ 1+(r-1)a/d_0 .
\end{equation}
Indeed quotient the spaces of coefficient differentials by the
common line of the central differential. Their joint rank is \(r-1\).
Choose a basis from their union, assigning each basis vector to
one path. Permutations of lift coordinates and measured slots act
transitively on paths and preserve ranks. A translate of \(A\)
contains on average \((r-1)a/d_0\) assigned basis vectors. This
proves \eqref{eq:rank}.

\begin{proof}[Proof of Theorem~\ref{thm:small}]
Fix a general true tuple of functions. Use the finite stratification
by reduced degrees as necessary. Group competitors by
the exact subset \(A\) of paths on which their functions agree
identically. Those agreeing on \(A\) have dimension at most
\(r-r(A)\) by the general fiber dimension theorem, with
\(r(\varnothing)=0\). A stratum whose projection
is of smaller dimension cannot contribute. On each remaining path
a particular competitor
agrees at only finitely many regular settings. Thus it suffices
that the number of settings outside \(A\) exceed \(r-r(A)\) for
each proper \(A\). In fact the incidence of competitors and such
settings then projects to a lower-dimensional subset of the entire
parameter space of settings.

For \(A=\varnothing\) this follows from \(36>35\) and \(49>48\).
For six paths put \(b=6-a>0\). By \eqref{eq:rank} we have
\(r-r(A)\le34b/6<6b\). For twelve paths put \(b=12-a>0\).
Then \(r-r(A)\le47b/12<4b\). All the inequalities are strict.
Consequently a general choice forces agreement of all path functions.
Apply Theorems~\ref{thm:full} and~\ref{thm:jump}.
\end{proof}

This is an identifiability argument. It uses neither extrapolation
to a pole nor a numerical algorithm for solving the joint equations.
The general settings may again be taken in short real intervals
in the strict interior.

\nextpage
\section{Information and its limits}\label{sec:end}

\lead{Why the path counts are possible}
For a fixed finitely supported measure on \(\R^m\), independent
random projections with total output dimension greater than \(m\)
give almost sure recovery under the assumptions of
\cite[Theorem~2]{Tanguy}. In particular five general scalar directions
suffice for a fixed finite set in dimension four. At equality
of dimensions an arbitrary collection of equally weighted points
leaves the relative permutations undetermined. The five-particle
example shows exactly this. These statements fix the set first, as in
Theorem~\ref{thm:full}. A list of directions for all sets of \(p\)
points must grow with \(p\) \cite{LS}.

Here the support of a polar configuration carries special incidences.
For \(k=1\), quadruples with a common affine dependence tie different
lists together. In higher rank, designated triples and directions
of differences do this job. The paths measure matrix entries, and
we only need to identify some of the entries to read the original
configuration. Section~\ref{sec:shear} explains why fewer paths
through one center leave an actual continuous ambiguity.

\lead{One lift column and polytopes}
For \(k=1\) the tree is the volume of a polytope \cite{Hodges,ABCHT}.
Take real coordinates with positive ordered maximal minors and the
center vector \((0,0,0,0,1)\) in the positive cone on the rows. If
\(P\subset\R^4\) has the vertices \(t_S\), then near the center
\[
     F_Z(s v^\T)=4!\int_P\frac{\dd^4 t}{(1+s\,v^\T t)^5}.
\]
So one path carries all moments of \(P\) in the direction \(v\).
Five general directions determine a fixed polytope in dimension four
from its moments \cite{GLPR}. The proof there also passes through
projected vertices without labels. Here the poles on four paths
suffice for \(n\ge6\), because each vertex belongs to a coplanar
quadruple (Lemma~\ref{lem:dual}).

\lead{What a reader can implement}
The tests use finite arithmetic once the poles are available. A
straight search over ordered triples per list is enough in the mixed
case with \(k\ge2\). The ratio comparisons require exact coincidences.
The one-column determinant test can be much larger. The seven-particle
design deliberately uses widely separated integers. None of the
bounds is a stability estimate for noisy observations.

\lead{What is determined about disks}
The recovery provides data for the individual equations, including
the relative row scales needed for their incidence with a lift. One
may change a target in the recovered chart, solve the equations there,
and test \eqref{eq:contact} on the individual answers. Even when
this procedure starts from scalar readings alone, the specified
target change remains part of the experiment.

The six-particle example shows what can fail on removing the order.
Its three strictly positive cycles agree on every ordinary tree
value while assigning different quartic equations to the same
dependency line. In the range of the inverse theorem the order is
recovered up to its dihedral ambiguity. Neither a first sheet nor
a direction of analytic continuation is specified by this inverse.
A rule for transporting a complex phase on marked disks would
require a further argument.

\nextpage
\phantomsection\pdfbookmark[1]{Verification and references}{back}
\section*{Verification}

The accompanying exact programs take scalar values from a determinant
recursion, and a separate reader recovers the hidden entries from the
path data. The tests in \data{frame} include the rational example, ten
finite-field cases from six to nine labels and two more eight-label
examples. These two compare the conic incidence computation before and
after reconstruction. In both the normalized polynomial of degree 23
over the field of order \(2^{61}-1\) agrees with its reference in every
coefficient. The programs in \data{polygon} check the five-point
determinant, six-point quartics and seven-point directions. The opening
lists and three root intervals come from \data{examples.py}. The guide
explains how to run the checks and redraw the figures. They certify the
examples and enter no general argument.

\clearpage
\section*{A note on process}
{\small\noindent
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research program.

The decision to circulate this paper, and the judgment that the process behind it makes the results worth a referee's time, are the author's. The results are offered as proof candidates pending external review. No priority claim is made.\par}

\vfill
\noindent\begin{minipage}{\linewidth}
\footnotesize\color{dim}\textcopyright\ 2026 Adam Guetz. Text and figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The accompanying original code is licensed under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.\end{minipage}

\end{document}